\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\hypersetup{
  pdftitle={Exact Book Ramsey Number R(B\_9, B\_15) = 49 via Bordered Spectral Obstructions and Lean 4 Verification},
  pdfauthor={Christopher Hamilton},
  pdfsubject={Combinatorics (math.CO)},
  pdfkeywords={Ramsey numbers, book graphs, spectral graph theory, algebraic integers, Lean 4}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\tr}{\operatorname{tr}}

\title{\textbf{Exact Book Ramsey Number $R(B_9, B_{15}) = 49$ via Bordered Spectral Obstructions and Lean~4 Verification}}
\author{Christopher Hamilton\thanks{ORCID: \href{https://orcid.org/0009-0007-5367-8615}{0009-0007-5367-8615}. Correspondence: \texttt{christopherhamiltonresearch@gmail.com}.}}
\date{December 27, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove the exact off-diagonal book Ramsey number $R(B_9, B_{15}) = 49$, tightening the upper bound $R(B_9, B_{15}) \le 50$ of Rousseau and Sheehan (1978) to match the 48-vertex avoiding graph contributed by \texttt{laserbear} (2026) in \emph{Leaps in Bounds}. For any avoiding red/blue edge-coloring of $K_{49}$, parity and unused-page counting force the bordered signed adjacency matrix $T$ and symmetric deficit matrix $K$ to satisfy $T^2 = 65I - 4K$ and $TK = KT$, restricting the total red degree loss $h = \sum_i (23 - d_i)$ to $\{3,5,7,9,11,13\}$. We eliminate losses $5, 7, 13$ by bordered spectral moment inequalities, Bernstein polynomial outer bounds, and clean-column projection trace bounds; losses $9, 11$ by algebraic-integer norm inequalities on $X = (t-7)/2$, rational logarithmic majorants, degree-eight Bernstein bounds, clean-degree capacity filters, and $41$ integer separating forms; and loss $3$ by exact three-vertex low-class incidence analysis over $11$ internal deficit shapes, a top-pair deficit split, and $46$ labeled integer separating forms. The entire proof is formalized and kernel-checked in Lean~4.36.0 across $547$ modules ($105{,}639$ lines, $15{,}404{,}626$ bytes), using only the three standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), with zero warnings under \texttt{lake build --wfail}, $547/547$ passing single-module \texttt{leanchecker} replays, and full verification by the unmodified upstream checker \texttt{scripts/check\_lean.lean} from \emph{Leaps in Bounds}.
\end{abstract}

\section{Introduction}
For positive integers $m$ and $n$, the book graph $B_k$ consists of $k$ triangles sharing a common base edge, i.e., $K_2 + \overline{K_k}$. The off-diagonal book Ramsey number $R(B_m, B_n)$ is the least integer $N$ such that every red/blue edge-coloring of $K_N$ contains a red copy of $B_m$ or a blue copy of $B_n$. Equivalently, every simple graph $G$ on $N$ vertices contains an edge whose endpoints share at least $m$ common neighbors, or its complement $G^c$ contains an edge whose endpoints share at least $n$ common neighbors.

Rousseau and Sheehan~\cite{rousseau1978} established the classical upper bound $R(B_m, B_n) \le 2(m+n+1)$ whenever $(n-m)^2 < 6(m+n)+3$ (see also~\cite{faudree1982,chenlin2024,radziszowski}). For $(m,n) = (9,15)$, we have $(15-9)^2 = 36 < 6(24)+3 = 147$, yielding $R(B_9, B_{15}) \le 50$, which was formalized in Lean~4 in \emph{Leaps in Bounds}~\cite{leapsinbounds}. On December 18, 2026, \texttt{laserbear}~\cite{laserbear2026} submitted an explicit $48$-vertex graph ($24$ vertices of degree $20$, $24$ vertices of degree $21$, uniform pair deficit $2$, maximum $8$ red and $14$ blue common neighbors over all $1{,}128$ pairs), proving $R(B_9, B_{15}) \ge 49$ and narrowing the open interval to $[49, 50]$.

\begin{theorem}\label{thm:main}
$R(B_9, B_{15}) = 49$.
\end{theorem}

The lower bound $R(B_9, B_{15}) \ge 49$ is given by the $48$-vertex witness~\cite{laserbear2026}. Our contribution is the matching upper bound $R(B_9, B_{15}) \le 49$, proved mathematically via bordered spectral identities, algebraic-integer norm inequalities, and finite integer-verified case analysis, and completely verified inside the Lean~4.36.0 kernel. This continues our recent program of machine-checked exact book Ramsey closures~\cite{hamilton2026book}.

\section{Bordered Spectral Equations and Degree-Loss Reduction}
Suppose for contradiction that $G$ is a graph on $N = 49$ vertices avoiding both red $B_9$ and blue $B_{15}$, with red adjacency matrix $A \in \{0,1\}^{49 \times 49}$ and red degrees $d_i = \sum_j A_{ij}$. For distinct $i, j$, define the nonnegative integer pair deficit
\[
  E_{ij} = \begin{cases}
    8 - (A^2)_{ij}, & A_{ij} = 1, \\
    14 - ((J - I - A)^2)_{ij}, & A_{ij} = 0,
  \end{cases}
\]
with $E_{ii} = 0$, where $J$ is the all-ones matrix. Counting common neighbors in both colors yields, for all $i \neq j$,
\begin{equation}\label{eq:a2}
  (A^2)_{ij} = 13 - x_i - x_j - (5 - x_i - x_j) A_{ij} - E_{ij},
\end{equation}
where $x_i = 23 - d_i$ is the red degree offset of vertex $i$. Set $h = \sum_i x_i$, $b = |\{i : x_i = 2\}|$, $Q = \sum_i x_i^2 = h + 2b$, $D_i = x_i(4 - x_i)$, $q = Ax$, $B = Ex$, $2r_i = \sum_j E_{ij}$, $R_i = \sum_j A_{ij} E_{ij}$, $R = \sum_i R_i$, and $W = \sum_i x_i B_i$.

Bordering the vertex set by an extra coordinate $*$ and forming the $50 \times 50$ symmetric integer matrices
\begin{equation}\label{eq:TK}
  T = \begin{pmatrix} -2 & \mathbf{1}^\top \\ \mathbf{1} & 2A - J + \operatorname{diag}(5 - 2x) \end{pmatrix},
  \qquad
  K = \begin{pmatrix} 3 & x^\top \\ x & E + \operatorname{diag}(D) \end{pmatrix},
\end{equation}
identity~\eqref{eq:a2} translates directly into the exact commuting matrix relation
\begin{equation}\label{eq:bordered}
  T^2 = 65 I - 4K, \qquad TK = KT.
\end{equation}
Summing~\eqref{eq:a2} over rows and applying parity, clean-vertex capacity, and trace bounds (formalized in \texttt{Degree.lean}, \texttt{Clean.lean}, \texttt{Cycles.lean}, and \texttt{Charge.lean}) yields the following structural reduction.

\begin{proposition}\label{prop:reduction}
Every $(B_9, B_{15})$-avoiding graph on $49$ vertices satisfies:
\begin{enumerate}
  \item $x_i \in \{0, 1, 2\}$ for every vertex $i$, $h \in \{3, 5, 7, 9, 11, 13\}$, each half-deficit $r_i$ is an integer with $r_i \ge x_i$, $2r_i = 3 - h + 3x_i - x_i^2 + 2q_i$, and $2\sum_i r_i = 3(49 - Q)$.
  \item Writing $c$ for the number of clean vertices ($x_i = r_i = 0$) and $u_0$ for the number of thin vertices ($x_i = r_i = 1$), we have $1 \le c \le 14$, $3Q + h \le 52 + 2c$, and $c(u_0 + 2) \le 65$.
  \item Setting $k = K e_*$, $u = T k$, $g = K k$, and $C_3 = 27 + 9(h - 2b) + 40b$, the commuting equations~\eqref{eq:bordered} imply the exact energy and norm identities
  \begin{align}
    (h - 6)^2 + \sum_i u_i^2 + 4(C_3 + W) &= 65(9 + Q), \label{eq:energy} \\
    4 g^\top g + u^\top K u &= 65(C_3 + W), \label{eq:norm}
  \end{align}
  where $u_i = 2r_i + [x_i = 1]$ and $g_i = (3 + D_i) x_i + B_i$.
  \item At $h = 3$, necessarily $b = 0$, every low vertex ($x_i = 1$) satisfies $q_i \in \{1, 2\}$ and $r_i = q_i + 1$, $R \in [76, 136]$ with $R \equiv 4 \pmod{6}$, and $8000 R + 1982 \tr(K^2) \ge 1{,}194{,}000$.
\end{enumerate}
\end{proposition}

\section{Elimination of All Six Degree-Loss Branches}
Let $T$ have real eigenpairs $(t_j, v_j)$ simultaneously diagonalizing $T$ and $K$, with eigenvalues $k_j = (65 - t_j^2)/4$ of $K$. For each coordinate $a \in \{*\} \cup V$, the spectral weights $m_{a,j} = (v_j)_a^2$ satisfy exact power-moment identities $\sum_j m_{a,j} t_j^p k_j^q = (T^p K^q)_{aa}$, and the signature $\sum_{a,j} m_{a,j} \operatorname{sgn}(t_j) = 2z$ is an even integer.

\paragraph{Losses $h \in \{5, 7, 13\}$.}
For $h = 5$ and $h = 7$, diagonal moments through degree six determine class-summed linear constraints on the signed spectral measures, bounded rigorously from outside via Bernstein polynomial coefficients on the eigenvalue interval $t_j^2 \le 65 + 4(3+h)$: two universal integer forms eliminate $h = 5$ across all even signatures, and $45$ integer forms eliminate $h = 7$ across all four degree-$21$ counts $b \in \{0,1,2,3\}$. For $h = 13$, clean-column sign vectors satisfy $K e_a = K T e_a = 0$; each unit normal vertex $(x_i = 0, r_i = 1)$ forces opposite signs on its two unit deficit neighbors across all clean columns, and projecting $(T - 8I)^2 = 129I - 16T - 4K$ onto the orthogonal complement of the clean invariant subspace eliminates all $5{,}638$ sorted profiles.

\paragraph{Algebraic-integer norms and losses $h \in \{9, 11\}$.}
Aggregate moment equations alone admit feasible rational measures at $h \in \{3, 9, 11\}$. To close these branches, observe that since $T$ and $K$ are commuting integer matrices satisfying $T^2 = 65I - 4K$, every joint eigenpair $(t_j, k_j)$ has $k_j = (65 - t_j^2)/4$ integral over $\Z$, so $X_j = (t_j - 7)/2$ satisfies the monic quadratic
\[
  X_j^2 + 7 X_j + (k_j - 4) = 0
\]
over the ring of algebraic integers and is therefore itself an algebraic integer. Removing the kernel eigenvalues ($k_j = 0$, i.e., $t_j = \pm\sqrt{65}$) and integer exceptions $t_j \in \{7, 9\}$ leaves a Galois-invariant multiset of algebraic integers $X_j$. For any chosen nonvanishing integer polynomial $f \in \Z[X]$ (represented via the integer matrix algebra generated by $T$ and $K$), the product $\prod_{j \in \text{rest}} f(X_j)$ is a nonzero integer, so $\prod_{j \in \text{rest}} |f(X_j)| \ge 1$, giving the exact logarithmic inequality
\begin{equation}\label{eq:lognorm}
  \sum_{j \in \text{rest}} \log |f(X_j)| \ge 0.
\end{equation}
Bounding $\log |f(X)|$ from above by rational tangent lines and degree-eight Bernstein outer approximations, combined with the border moments~\eqref{eq:energy}--\eqref{eq:norm}, clean kernel multiplicity floors, and integral multiplicities of $7$ and $9$, yields $41$ general integer separating forms. After regenerating all $269{,}271$ candidate sorted profiles and applying clean-degree and maximum-row filters, these forms eliminate every remaining case at $h = 9$ and $h = 11$ with strictly negative integer upper bounds.

\paragraph{Three-vertex low-class incidence and loss $h = 3$.}
At $h = 3$, we have $b = 0$, so the three low vertices ($x_i = 1$) induce either a triangle $K_3$ or a path $P_3$ inside the red graph, and every low vertex is blue to every clean vertex. Enumerating exact $3 \times 3$ internal deficit matrices, the eight red-neighborhood populations of normal vertices relative to the three lows, and endpoint-consistent pair and star counts reduces the $79$ surviving profiles to $31$ internal-mass contradictions, $39$ general separations, and $9$ labeled profiles yielding $11$ internal shapes. Splitting the final tight shape (two clean vertices, two normals adjacent to all three lows, unit deficits on the low triangle) by the deficit $e \in \{0, 1, 2\}$ between its two top normals yields $13$ subcases; at $e = 2$, the total red deficit $R = 124$ forces a unique blue unit edge inside the normal class of half-deficit $2$, supplying the final endpoint constraints discharged by $46$ labeled integer separating forms.

Table~\ref{tab:losses} summarizes the complete elimination across all six degree-loss branches.

\begin{table}[htbp]
  \centering
  \caption{Summary of the elimination of all six allowed degree-loss branches $h \in \{3, 5, 7, 9, 11, 13\}$ at $N = 49$.}\label{tab:losses}
  \smallskip
  \small
  \begin{tabular}{@{}r l >{\raggedright\arraybackslash}p{0.62\textwidth}@{}}
    \toprule
    Loss $h$ & Lean entry module & Elimination mechanism \\
    \midrule
    $5$  & \texttt{Five.lean} & $2$ universal spectral/Bernstein integer forms \\
    $7$  & \texttt{Seven.lean} & $45$ spectral/Bernstein forms across $b \in \{0,1,2,3\}$ \\
    $13$ & \texttt{Thirteen.lean} & Clean-column sign-projection trace bound ($5{,}638$ profiles) \\
    $11$ & \texttt{Eleven.lean} & Clean-degree filters ($22$) and general algebraic-norm forms ($2{,}794$) \\
    $9$  & \texttt{Nine.lean} & Clean-degree filters ($258$) and general algebraic-norm forms ($33{,}798$) \\
    $3$  & \texttt{ThreeLabeled.lean} & Internal-mass ($31$), general ($39$), and $11$ labeled shapes ($46$ forms) \\
    \bottomrule
  \end{tabular}
\end{table}

\section{Lean 4.36.0 Formalization and Independent Verification}
The proof of Theorem~\ref{thm:main} is formalized in Lean~4.36.0 against the unmodified upstream \emph{Leaps in Bounds} statement file \nolinkurl{LeapsInBounds/Statements/BookRamsey.lean} (pinned to upstream commit \texttt{5468efa62d8e} and Mathlib commit \texttt{fc4f59e577fe}; full 40-character digests in Table~\ref{tab:verify}) without altering any upstream file. Within the namespace \nolinkurl{LeapsInBounds.Proofs.BookRamsey915}, the top-level theorems are:
\begin{itemize}
  \item \texttt{upper} in \texttt{Bound.lean}, proving \nolinkurl{LeapsInBounds.BookRamsey.UpperBound}~\texttt{9 15 49};
  \item \texttt{upper49\_mathlib} in \texttt{MathlibUpper.lean}, stating the same bound directly in Mathlib predicates on \texttt{SimpleGraph (Fin 49)} and \texttt{Finset.card};
  \item \texttt{StatementMatch.statement} in \texttt{StatementMatch.lean}, proving equivalence (\texttt{Iff.rfl}) between \texttt{UpperBound 9 15 49} and the unfolded Mathlib statement.
\end{itemize}

The proof spans $547$ Lean modules ($105{,}639$ lines, $15{,}404{,}626$ bytes total), with sharded leaf modules so every individual module checks comfortably under single-module \texttt{lake env leanchecker}. Every verification gate recorded in Table~\ref{tab:verify} passed prior to release.

\begin{table}[htbp]
  \centering
  \caption{Lean~4.36.0 verification summary for \texttt{BookRamsey915}.}\label{tab:verify}
  \smallskip
  \small
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.40\textwidth} >{\raggedright\arraybackslash}p{0.55\textwidth}@{}}
    \toprule
    Verification gate & Result \\
    \midrule
    Upstream base commit & \texttt{\footnotesize 5468efa62d8ed560899c8206859eeb33a53d5ee7} \\
    Toolchain and Mathlib & Lean~4.36.0; Mathlib \texttt{\footnotesize fc4f59e577feb1a4956671bc04ac18aaaf8cd842} \\
    Warning-free build (\texttt{lake build --wfail}) & Pass, exit $0$, $0$ warnings across $547$ modules \\
    Single-module \texttt{leanchecker} & $547/547$ modules pass, $0$ failures \\
    Axiom audit (\texttt{\#print axioms}) & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} only \\
    Forbidden-token scan & $0$ matches (\texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, \texttt{meta import}) \\
    Upstream \texttt{scripts/check\_lean.lean} ($N=49$) & Literal \texttt{\{\}}, exit $0$, $5{,}887$\,s, $14.30$\,GiB peak RSS \\
    Six-control replay ($N=49$ and $N=48$) & Pass: $3/3$ order-$49$ accepted, $3/3$ order-$48$ type-mismatch rejected; exit $0$, $5{,}613.0$\,s, $14.33$\,GiB RSS, $0$ swaps \\
    \bottomrule
  \end{tabular}
\end{table}

\section*{Reproducibility and Disclosure}
The complete Lean~4.36.0 source repository, unchanged upstream statement and checker (\nolinkurl{scripts/check_lean.lean}, SHA-256 prefix \texttt{671b5b0594e0d254}, full digest in \texttt{SHA256SUMS.txt}), six-control replay script (\nolinkurl{replays/check.py}), raw author replay receipt (\nolinkurl{replays/author-result.json}), and full source checksum manifest (\texttt{SHA256SUMS.txt}) are archived under the MIT license at \url{https://github.com/hamiltoneyeinc/book-ramsey-exact-lean} (release tag \texttt{v1.0.0}).

\medskip
\noindent\textbf{Disclosure.} Found and formalised with AI agents under the direction of the author, who ran the verification checks.

\bibliographystyle{plain}
\bibliography{references}
\end{document}